\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Precision limits for dephased quantum clocks with collective detection},pdfauthor={Mark Gladden},pdfsubject={Precision limits for dephased quantum clocks with collective detection}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\theoremstyle{remark}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\cond}{cond}
\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\Exp}{Exp}
\newcommand{\E}{\mathbb E}
\newcommand{\C}{\mathbb C}

\newcommand{\Id}{\mathsf I}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\cA}{\mathcal A}

\newcommand{\cE}{\mathcal E}
\newcommand{\cK}{\mathcal K}

\newcommand{\Rprec}{\mathcal R}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\ip}[2]{\left\langle#1,#2\right\rangle}
\newcommand{\Bprec}[2]{139392\,#1^2\log^2(572\,#1\,#2)}
\title{Precision limits for dephased quantum clocks\\with collective detection}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{7 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
Can a stronger collective detector overcome dephasing and recover a dimensional advantage in ticking precision? We study the complete first-detection time $T$ of a finite-dimensional quantum system with a time-independent Hamiltonian, uniform complete dephasing at rate $\gamma$, and a flat rank-one detector. For every detector rate, every Hermitian Hamiltonian of bandwidth $h$, and every density-matrix preparation, we prove an explicit upper bound on $\mathcal R=(\mathbb ET)^2/\operatorname{Var}T$ that grows at most as $\log^2d$ at fixed $h/\gamma$. No lower bound on the slow decay rates is required. The central estimate controls the Hamiltonian compressed to the dissipator's exact slow subspace relative to the small dissipative eigenvalues. A uniformly conditioned change of inner product and established numerical-range and Mellin calculus then bound the complete waiting law. An exact commuting control and strong-detector limits distinguish long-lived states from precise ticks: rare late detections can dominate moments even when the fast-time distribution converges to an exponential. Complementary detector and preparation bounds specify which conclusions extend beyond the flat detector. Repeated-tick precision is covered under a renewal reset assumption; attainability of the logarithmic-square ceiling remains open.
\end{abstract}
\vspace{0.7em}]

\section{Introduction}\label{sec:introduction}
An autonomous ticking device converts internal evolution into a random detection time. Its precision depends on both the mean interval and its fluctuations, so a long-lived state need not be a good clock. Quantum dimensional advantages, engineered transport clocks, and precision--resolution trade-offs show that different resources constrain different aspects of timekeeping~\cite{Woods2022,Meier2025,Meier2023,Nelmes2026}. Collective Fourier-mode emission also provides a microscopic route to coherent clocks without added dephasing~\cite{PourTakDostWoods2023}. Here the question is specific: at a fixed ratio of coherent bandwidth to complete dephasing, can an arbitrarily strong collective detector restore polynomial growth of first-detection precision with Hilbert-space dimension?

We prove a uniform ceiling for a flat rank-one detector: $\mathcal R=O(\log^2d)$ at bounded $h/\gamma$, for arbitrary time-independent Hermitian $H$ and arbitrary density preparation. The detector rate, phases, Hamiltonian, and preparation may all vary with $d$. The theorem does not assume that the slowest decay rate stays away from zero. Its content is an upper bound on precision, not a construction attaining this scaling; the constants and the bandwidth dependence are conservative.

The closest physical predecessor is the collective-sink model of Celardo, Poli, Lussardi, and Borgonovi~\cite{Celardo2014}. For uniform site dephasing on a symmetric ring, they derived a closed survival law and a strong-loss decay rate proportional to the dephasing rate divided by the number of sites. Their Hamiltonian commutes with the collective projection. We retain that attributed closure as an exact control, then address arbitrary Hamiltonians. The added difficulty is to control the \emph{complete relative variance}, including late detections, uniformly over the detector rate.

The proof's physical input is a relative bound on the Hamiltonian within the dissipator's actual slow subspace. A modified inner product turns this bound into a uniform sector estimate, even when the slow rates vanish. The subsequent numerical-range estimate is due to Crouzeix and Palencia~\cite{CrouzeixPalencia2017}; matrix fractional moments and Mellin calculus are established tools~\cite{BladtCampilloNielsen2014}. Modified energies, Schur complements, and quantum hypocoercivity provide the broader methodological context~\cite{Bouin2020,Bernard2022,Fang2024,AgrestiHussein2023}. The contribution here is the physical slow-space calculation and its explicit uniform estimates.

Table~\ref{tab:comparison} separates the resources controlled by nearby results. In particular, a maximal tick-rate bound retains $\kappa\mathbb ET$, whereas an activity bound retains both jump activity and a quantum correction. These comparisons do not exclude other applications of the earlier theorems. They identify the additional control supplied by the present proof.

\begin{table*}[t]
\caption{Closest comparisons and the resource each controls. The notation in the middle column is translated to the present model where applicable. A different controlled quantity is not a theorem of non-implication.}\label{tab:comparison}
\centering\small
\begin{tabularx}{\textwidth}{@{}p{0.20\textwidth}p{0.35\textwidth}X@{}}
\toprule
Work & Controlled quantity or resource & Relation to the present result\\
\midrule
Celardo et al.~\cite{Celardo2014} & Exact survival closure and collective slow decay under a commuting ring Hamiltonian. & Direct physical predecessor of the solvable control; arbitrary $H$ and full-law relative variance require further estimates.\\
Meier et al.~\cite{Meier2023} & $\mathcal R\le\kappa^2(\mathbb ET)^2$, with $\kappa$ the maximal tick rate. & General accuracy--resolution constraint; its displayed resource still depends on detector strength and the mean interval.\\
Vu--Saito~\cite{VuSaito2022} & First-passage fluctuations constrained by total jump activity and a quantum correction. & Dephasing events contribute to activity even when only the terminal detection is recorded; the quantum correction must be retained.\\
Bakewell-Smith et al.~\cite{BakewellSmith2025}; Menczel et al.~\cite{Menczel2026} & First-passage tail/concentration bounds with dynamical scales; relations between fixed-time and first-passage ensembles. & These address complementary fluctuation questions. Here the target is a lower relative-variance bound uniform in $\kappa$.\\
Present theorem & Complete first-detection precision, with $h/\gamma$ fixed and arbitrary $\kappa>0$. & Flat rank one and uniform complete dephasing give an explicit $O(\log^2d)$ ceiling; renewal resets are needed for repeated-tick interpretation.\\
\bottomrule
\end{tabularx}
\end{table*}

Section~\ref{sec:model} states the model and quantitative result. Section~\ref{sec:commuting} explains the physical obstruction through exact controls. Section~\ref{sec:proof} proves the bound, and Section~\ref{sec:other} collects the distinct detector and preparation regimes. Detailed extensions and the precise formal-verification scope are kept in the appendices.

\section{Model and main result}\label{sec:model}
Let $\mathcal H=\C^d$ and fix an orthonormal basis $\{|j\rangle\}_{j=1}^d$. Write
\begin{equation}
 \Delta(X)=\sum_{j=1}^d|j\rangle\langle j|X|j\rangle\langle j|
 \label{eq:pinching}
\end{equation}
for complete diagonal pinching. Matrices form a complex Hilbert space with $\ip{X}{Y}=\tr(X^\dagger Y)$ and norm $\norm{X}_2$. Unsubscripted norms of matrices on $\mathcal H$ are spectral norms; superoperator norms are induced by the Hilbert--Schmidt norm. The Hamiltonian $H=H^\dagger$ is time independent, and $\hbar=1$.

The unnormalized state before the first recorded detection evolves as
\begin{align}
 \rho_t&=e^{-t\cA}\rho,\nonumber\\
 \cA(X)&=i[H,X]+\gamma(X-\Delta X)
              +\frac\kappa2(PX+XP),\label{eq:model}\\
 P&=|v\rangle\langle v|,\qquad |v_j|^2=\frac1d,
 \qquad\gamma,\kappa>0.\nonumber
\end{align}
The dephasing is a physical Lindblad process with unrecorded jumps $\sqrt\gamma|j\rangle\langle j|$: every off-diagonal entry in this basis is damped at the same rate $\gamma$. The recorded effect is $F=\kappa P$, so $\kappa$ is the instantaneous detection rate for the bright preparation $\rho=P$, while a basis state has instantaneous detection rate $\kappa/d$. ``Collective'' refers to this common coherent detection channel. Thus $e^{-t\cA}$ is completely positive and trace decreasing. Its survival function and detection density are
\begin{equation}
 S_\rho(t)=\tr\rho_t,\qquad
 p_\rho(t)=\kappa\tr(P\rho_t)=-S_\rho'(t).
 \label{eq:law}
\end{equation}
Here $\rho\succeq0$ and $\tr\rho=1$ are arbitrary. The observable is the waiting time to the first recorded event; it is not an estimate of an unknown transition frequency. If every tick instantaneously resets the device to the same $\rho$, the intervals are independent and identically distributed. For the tick count $N(t)$, renewal theory then gives
\begin{equation}
 \lim_{t\to\infty}\frac{\operatorname{Var}N(t)}{\mathbb EN(t)}
 =\frac{\operatorname{Var}T}{(\mathbb ET)^2}=\mathcal R^{-1}.
 \label{eq:renewal}
\end{equation}
The reset map $\mathcal J(X)=\kappa\tr(PX)\rho$ realizes this idealization with the same effect $F$. Reset duration and correlated intervals are not included in~\eqref{eq:renewal}; general clock frameworks distinguish those settings~\cite{Silva2023,Correlated2026}.

Define
\begin{align}
 h&=\lambda_{\max}(H)-\lambda_{\min}(H),\qquad
 b=\frac h\gamma,\nonumber\\
 M&=\sqrt{d\,\tr\rho^2},\qquad 1\le M\le\sqrt d.
 \label{eq:resources}
\end{align}
The scalar $h$ is also $\norm{i[H,\cdot]}$. The dimension $d$ is that of the modeled Hilbert space (for example, a single-excitation sector), and $h$ is its total spectral width. Uniform pinching dephasing is not a general model of local dephasing on a many-qubit tensor product. All logarithms below are natural.

\begin{theorem}[Uniformity in the detector rate]\label{thm:main}
For the model~\eqref{eq:model} with $d\ge3$, eventual detection has probability one and every nonnegative integer moment of $T$ is finite. With
\begin{equation}
 L=1+b+6b^2,
 \label{eq:L}
\end{equation}
the complete waiting law, with $\Rprec=(\E T)^2/\Var T$, satisfies
\begin{equation}
 \boxed{\Rprec\le\Bprec{L}{M}.}
 \label{eq:mainbound}
\end{equation}
The same $L$ works for every $\kappa>0$, every flat detector phase pattern, every Hermitian $H$ of bandwidth $h$, and every density matrix $\rho$.
\end{theorem}

In particular, $\Rprec=O(\log^2d)$ at bounded $h/\gamma$. This remains true for families whose detector rates diverge or whose smallest decay rates vanish. The numerical prefactor and the dependence on $b$ have not been optimized; the theorem is a scaling ceiling, not an estimate of an optimal device's precision. A separate preparation bound is much stronger for a maximally mixed reset: $\mathcal R_{I/d}\le3$ (Section~\ref{sec:other}).

The spectral construction used in the proof requires $d\ge3$. For $d=2$, the support-coverage estimate in Proposition~\ref{prop:support} gives~\eqref{eq:mainbound} with $L_2=2+6b$. For $d=1$, the law is exponential and $\Rprec=1$. If a single expression is needed in all dimensions, one may replace $L$ by $\max\{1+b+6b^2,2+6b\}$.

\begin{corollary}[Relative time windows and fixed acceptance]\label{cor:windows}
Under Theorem~\ref{thm:main}, put
\begin{equation}
 B_{\log}=\frac{22L}{\pi}\,[2\log(572LM)+1].
 \label{eq:Blog}
\end{equation}
Then, for $0<u<v$,
\begin{align}
 t\,p_\rho(t)&\le B_{\log},\label{eq:densitybound}\\
 \Pr(u\le T\le v)&\le\min\{1,B_{\log}\log(v/u)\}.
 \label{eq:windowbound}
\end{align}
For any fixed acceptance rule on the unchanged experiment, with retained probability $q>0$, the accepted waiting time obeys
\begin{equation}
 \Rprec_{\mathrm{acc}}\le\frac{64B_{\log}^2}{q^2}.
 \label{eq:acceptance}
\end{equation}
The acceptance event may depend on recorded time and channel, but it does not change the generator by feedback or an additional intervention.
\end{corollary}

These statements concern the whole distribution. They therefore remain applicable to preparations whose dark-state weight tends to zero as $\kappa$ or $d$ changes. The bounds make no assertion of a uniform asymptotic expansion for such preparations.

\section{An exact collective-sink control}\label{sec:commuting}
Before proving the theorem, an exactly solvable specialization separates collective survival from precision and identifies the role of commutation. In this section only, allow $P$ to have rank $r$, with
\begin{equation}
 \Delta(P)=aI,\qquad a=\frac rd\in(0,1),\qquad [H,P]=0.
 \label{eq:commutingassumptions}
\end{equation}
Keep uniform dephasing and detector effect $\kappa P$.

\begin{proposition}[Complete two-state law]\label{prop:commuting}
Let $q_0=\tr(P\rho)$. The entire first-detection law equals that of a two-state killed Markov chain with transient masses $u=S-q$ and $q=\tr(P\rho_t)$:
\begin{equation}
 \frac d{dt}\binom uq=-C\binom uq,\qquad
 C=\begin{pmatrix}
 \gamma a&-\gamma(1-a)\\
 -\gamma a&\kappa+\gamma(1-a)
 \end{pmatrix},
 \label{eq:twostate}
\end{equation}
initialized at $(1-q_0,q_0)^T$. Its precision satisfies
\begin{equation}
 \Rprec\le\frac{2}{2-a},
 \label{eq:commutingceiling}
\end{equation}
with equality for a dark preparation $q_0=0$ and $\kappa=\gamma$.
\end{proposition}

\begin{proof}
Trace duality and~\eqref{eq:commutingassumptions} give
\begin{equation}
 S'=-\kappa q,\qquad
 q'=\gamma a S-(\gamma+\kappa)q.
 \label{eq:survivalclosure}
\end{equation}
Since $u,q\ge0$, this is the physical two-state system~\eqref{eq:twostate}; equality holds at the level of survival functions, not only moments. Put $B=\kappa+\gamma$, $D=\kappa\gamma a$, and $z=B-\kappa q_0$. Integration gives
\begin{equation}
 \mu=\frac zD,\quad m_2=\frac{2(B\mu-1)}D,\quad
 \Rprec=\frac{z^2}{2Bz-z^2-2D}.
 \label{eq:commutingmoments}
\end{equation}
The derivative of the last expression with respect to $z$ has the sign of $Bz-2D$, so any interior critical point is a minimum. The bright endpoint has
\begin{equation}
 \Rprec_{\mathrm{bright}}=\frac{\gamma}{\gamma+2\kappa(1-a)}\le1;
 \label{eq:brightprecision}
\end{equation}
the dark endpoint has
\begin{equation}
 \Rprec_{\mathrm{dark}}=
 \frac{(\kappa+\gamma)^2}{(\kappa+\gamma)^2-2\kappa\gamma a}
 \le\frac2{2-a}.
 \label{eq:darkprecision}
\end{equation}
The final inequality uses $\kappa\gamma/(\kappa+\gamma)^2\le1/4$.
\end{proof}

For rank one, the symmetric-ring specialization of~\eqref{eq:survivalclosure} is already present in Celardo et al.~\cite{Celardo2014}, Eqs.~(8)--(13). Their notation maps as $N=d$, $\gamma_\phi=\gamma$, and $\gamma_{\mathrm{paper}}=\kappa/d$; their survival variable is $S$ and their summed off-diagonal variable is $d q-S$. Their leading slow exponent in the strong-detection regime, Eq.~(14), becomes $-\gamma/d$. We use this closure as an attributed solvable control. Earlier work by Grad, Hernandez, and Mukamel~\cite{Grad1988} formulates uniform site dephasing in Liouville space and derives an explicit biexponential dimer survival law (their Secs.~III--IV). Celardo et al. identify that radiative-aggregate analysis as an antecedent of their survival formula. The generic phase-type moment calculus is likewise established~\cite{BladtCampilloNielsen2014}.

\begin{figure}[t]
 \centering
 \includegraphics[width=\columnwidth]{commuting_control.pdf}
 \caption{Exact commuting control, with a flat rank-one projection in $d=8$. (a) Bright-reset survival at $\kappa/\gamma=100$; $x=\kappa t$. The dashed exponential is the limiting fast-time law and does not reproduce the late tail. (b) Full-law precision from Eqs.~\eqref{eq:brightprecision} and~\eqref{eq:darkprecision}; the dotted line is the sharp commuting ceiling $16/15$. These are exact formulas for the commuting subclass, not simulations or evidence for an optimal noncommuting scaling. The rank-one survival mechanism has the predecessor described in Ref.~\cite{Celardo2014}.}
 \label{fig:commuting}
\end{figure}

The sharp ceiling cannot be transferred to noncommuting Hamiltonians. For $d=2$, take $\gamma=1$, $\kappa=20$,
\begin{equation}
 P=\frac12\begin{pmatrix}1&1\\1&1\end{pmatrix},\quad
 \rho=\frac12\begin{pmatrix}1&-1\\-1&1\end{pmatrix},\quad
 H=\begin{pmatrix}-5&0\\0&5\end{pmatrix}.
 \label{eq:qubitexample}
\end{equation}
Exact inversion of the four-dimensional no-detection generator gives
\begin{equation}
 \E T=\frac{331}{1110},\quad
 \E T^2=\frac{77351}{616050},\quad
 \Rprec=\frac{109561}{45141}>\frac43.
 \label{eq:qubitmoments}
\end{equation}
Thus the commuting precision ceiling does not extend to arbitrary $H$. Theorem~\ref{thm:main} addresses that larger family by a separate argument.

Rare tails give a second warning. For fixed $d,H,\gamma,P$ and a bright preparation $\rho=P\rho P$, the strong-detector calculation in Appendix~\ref{app:zeno} yields
\begin{align}
 \kappa T&\ \Rightarrow\ \Exp(1),\nonumber\\
 \E(\kappa T)&\longrightarrow\frac1a,\qquad
 \Rprec=\frac{\gamma}{2(1-a)\kappa}+O(\kappa^{-2}).
 \label{eq:brighttail}
\end{align}
The scaled waiting times are not uniformly integrable. A bright reset usually clicks on the scale $1/\kappa$, but a rare dephasing-induced dark excursion has leading weight $\gamma(1-a)/\kappa$ and decay time $1/(\gamma a)$. This small late component affects the complete moments. For the main rank-one bright reset $\rho=P$, the identity $\mathcal A I=\kappa P$ gives the particularly clear comparison
\begin{equation}
 \mathbb E_P(\kappa T)=d\quad\hbox{for every }\kappa>0,
 \qquad \kappa T\Rightarrow\operatorname{Exp}(1).
 \label{eq:brightmeancontrast}
\end{equation}
Indeed $\mathcal A^{-1}P=I/\kappa$ and the mean is its trace. The weak limit has mean one, but the complete scaled law has mean $d$. This exact identity is specific to the rank-one bright reset; the general bright-state statements in Appendix~\ref{app:zeno} are asymptotic. The commuting model makes the rare tail directly visible in Figure~\ref{fig:commuting}.

\section{Proof of the uniform bound}\label{sec:proof}
Multiplying all rates by a common positive constant rescales $T$ and leaves $\mathcal R$ unchanged. Our useful control is angular: the bound on the norms of imaginary powers depends on the numerical-range angle and remains uniform as the spectrum approaches zero.

The proof has four steps. Lemma~\ref{lem:slow} identifies the slow dissipative modes. Lemma~\ref{lem:relative} controls coherent motion \emph{relative} to their decay rates. Lemma~\ref{lem:metric} converts that estimate to a uniformly conditioned sector, and Lemma~\ref{lem:mellin} prevents excessive concentration of logarithmic waiting time. The last step depends on the sector angle, not on a positive lower bound for the slowest decay rate.

We work in Hilbert--Schmidt operator space. A diagonal unitary sends $v_j=e^{i\theta_j}/\sqrt d$ to $1/\sqrt d$. It commutes with pinching, preserves bandwidth and purity, and conjugates the full no-detection dynamics. We may therefore take $P_{ij}=1/d$.

Divide the generator by $\gamma$ and put $\tau=\kappa/\gamma$. For the proof, write
\begin{equation}
 A=D+K,\quad D=\Id-\Delta+\frac\tau2\{P,\cdot\},
 \quad K=i[\widehat H,\cdot],\quad \widehat H=H/\gamma.
 \label{eq:scaled}
\end{equation}
Here $D=D^\dagger\succeq0$, $K^\dagger=-K$, and $\norm K=b$. Centering $\widehat H$ by a scalar does not change $K$ and gives $\norm{\widehat H}=b/2$.

\subsection{The dissipator's exact slow subspace}\label{sec:slow}
\begin{figure}[t]
\centering\includegraphics[width=\columnwidth]{slow_dissipative_rates.pdf}
\caption{Exact slow rates of the dissipator $D$ in units of $\gamma$, from Eqs.~\eqref{eq:scalarroot} and~\eqref{eq:standardroot}. Solid curves show $\lambda_0$ (multiplicity one); dashed curves show $\lambda$ (multiplicity $d-1$). At strong detection they approach $1/d$ and $2/d$, while the remaining dissipative rates are at least one. These are rates of the self-adjoint dissipator, not the full noncommuting generator. The lack of a dimension-uniform dissipative gap motivates the relative estimate in Lemma~\ref{lem:relative}.}\label{fig:slowrates}
\end{figure}

The detector $P$ acts on the physical Hilbert space. The spectral projections $\mathsf P_s,\mathsf Q_s$ used below instead act on the $d^2$-dimensional Hilbert--Schmidt space. Their slow range has dimension $d$ and is distinct from the dark operator algebra $(I-P)\mathcal B(\mathcal H)(I-P)$, whose dimension is $(d-1)^2$ for rank one.

Put $a=1/d$. Let $\lambda_0$ and $\lambda$ denote the smaller roots of
\begin{align}
 \lambda_0^2-(1+\tau)\lambda_0+a\tau&=0,\label{eq:scalarroot}\\
 \lambda^2-(1+\tau/2)\lambda+a\tau&=0.
 \label{eq:standardroot}
\end{align}
For $d\ge3$ and $\tau>0$, evaluation of the quadratics at $0,a,2a$ shows
\begin{equation}
 0<\lambda_0<a,\qquad0<\lambda<2a<1.
 \label{eq:rootinterval}
\end{equation}
Set
\begin{equation}
 c_0=\frac{\lambda_0}a=\frac\tau{1+\tau-\lambda_0},\qquad
 c=\frac{\lambda}{2a}=\frac\tau{2+\tau-2\lambda}.
 \label{eq:rootcoefficients}
\end{equation}
Then $0<c_0,c<1$. Rationalizing the smaller roots also gives $c_0\le2c$, since
\begin{equation}
 \frac{c_0}{2c}=
 \frac{1+\tau/2+\sqrt{(1+\tau/2)^2-4a\tau}}
      {1+\tau+\sqrt{(1+\tau)^2-4a\tau}}\le1.
 \label{eq:rootcomparison}
\end{equation}

\begin{lemma}[Slow dissipative space]\label{lem:slow}
For a diagonal $U=\diag(u)$ with $\sum_j u_j=0$, define
\begin{equation}
 X_0=I-c_0P,\qquad X_u=U-c(PU+UP).
 \label{eq:slowoperators}
\end{equation}
These operators span the complete $d$-dimensional spectral subspace of $D$ below $1$. They satisfy
\begin{equation}
 DX_0=\lambda_0X_0,\qquad DX_u=\lambda X_u,
 \label{eq:eigenoperators}
\end{equation}
and the scalar and traceless families are orthogonal. With
\begin{equation}
 z_0=1-a(2c_0-c_0^2),\qquad g=1-4ac+2ac^2,
 \label{eq:Gramfactors}
\end{equation}
their Gram identities are
\begin{align}
 \norm{X_0}_2^2&=d z_0, &z_0&\ge1-a\ge\tfrac23,\nonumber\\
 \ip{X_u}{X_w}&=g\ip uw, &g&\ge1-2a\ge\tfrac13.
 \label{eq:Gram}
\end{align}
The orthogonal complement has dissipative floor $1$.
\end{lemma}

\begin{proof}
The identities $P^2=P$, $\Delta(P)=aI$, $PUP=0$, and $\Delta(PU+UP)=2aU$ give~\eqref{eq:eigenoperators} using~\eqref{eq:scalarroot}--\eqref{eq:rootcoefficients}. Expanding the Hilbert--Schmidt products gives~\eqref{eq:Gram}. In particular,
$g=1-2a+2a(c-1)^2$ and $z_0=1-a+a(c_0-1)^2$. The positive Gram factors and orthogonality produce $d$ independent eigenoperators below $1$.

Since $D\succeq\Id-\Delta$, its Rayleigh quotient is at least $1$ on the codimension-$d$ subspace $\ker\Delta$. The min--max principle therefore permits at most $d$ eigenvalues below $1$, counted with multiplicity. The exhibited eigenoperators exhaust them. This proves the fast floor and, since the slow eigenvalues are positive, $D\succ0$.
\end{proof}

Let $\mathsf P_s$ be the orthogonal slow projection and $\mathsf Q_s=\Id-\mathsf P_s$. In this split,
\begin{gather}
 D=\begin{pmatrix}S&0\\0&T_f\end{pmatrix},\qquad
 S=\lambda_0\oplus\lambda I_{d-1},\nonumber\\
 0<S<I,\qquad T_f\succeq I.
 \label{eq:split}
\end{gather}
Every finite $A=D+K$ is strictly accretive. This proves exponential stability, and hence normalization and finite nonnegative integer moments in Theorem~\ref{thm:main}, without a connectedness assumption on $H$.

\subsection{Relative control of the slow Hamiltonian}\label{sec:relative}
The small eigenvalues of $S$ cannot simply be discarded. Instead the physical commutator yields
\begin{lemma}[Relative slow-block bound]\label{lem:relative}
For $C=\mathsf P_sK\mathsf P_s$,
\begin{equation}
 \norm{S^{-1/2}CS^{-1/2}}\le6b.
 \label{eq:relative}
\end{equation}
\end{lemma}

\begin{proof}
For traceless diagonal $U=\diag(u)$ and $V=\diag(v)$, direct multiplication gives
\begin{equation}
 [X_v,X_u^\dagger]=-c(2-c)(VPU^\dagger-U^\dagger PV).
 \label{eq:commutatorstandard}
\end{equation}
Thus $\ip{X_u}{KX_v}=i\tr(\widehat H[X_v,X_u^\dagger])$ is the zero-sum-coordinate compression of the matrix
\begin{equation}
 -ia c(2-c)(\widehat H-\widehat H^T).
 \label{eq:transpose}
\end{equation}
The transpose in this formula is essential for complex Hermitian Hamiltonians. An adjoint would incorrectly make the expression vanish. Since $\norm{\widehat H-\widehat H^T}\le b$, dividing by the Gram factor and then by $\lambda=2ac$ bounds the normalized traceless block by
\begin{equation}
 \frac{(2-c)b}{2g}\le3b.
 \label{eq:standardnorm}
\end{equation}

The scalar--scalar entry is zero. The other commutator is
\begin{equation}
 [X_u,X_0]=-c_0(1-c)[U,P].
 \label{eq:commutatorscalar}
\end{equation}
The coefficient vector of $\tr(\widehat H[U,P])$ is the diagonal of $P\widehat H-\widehat HP$, whose Euclidean norm is at most $2\sqrt a\norm{\widehat H}\le\sqrt a b$. Dividing by $\sqrt{dz_0}$, $\sqrt g$, and $\sqrt{\lambda_0\lambda}=a\sqrt{2c_0c}$ bounds the relative off-diagonal block by
\begin{equation}
 b(1-c)\sqrt{\frac{c_0}{2c}}\frac1{\sqrt{z_0g}}
 \le\frac{3b}{\sqrt2}.
 \label{eq:scalarnorm}
\end{equation}
Here we used~\eqref{eq:rootcomparison} and~\eqref{eq:Gram}. The norm of the full skew block is at most the sum of the traceless-block norm and the off-diagonal-block norm, hence at most $(3+3/\sqrt2)b<6b$. The coefficients $c_0,c$ cancel the corresponding small eigenvalues in this normalization; the remaining Gram factors have dimension-uniform lower bounds for $d\ge3$.
\end{proof}

Equation~\eqref{eq:relative} is where the flat physical detector enters decisively. It bounds coherent motion in units of the small dissipative rates themselves. Positivity of an arbitrary added loss superoperator alone would not supply this relation.

\subsection{A uniformly conditioned metric}\label{sec:metric}
In~\eqref{eq:split}, write
\begin{equation}
 K=\begin{pmatrix}C&B\\-B^\dagger&K_f\end{pmatrix},\qquad
 q=6b,\quad L=1+b+bq.
 \label{eq:Kblocks}
\end{equation}
Keep $q=6b$ in the following estimate. Define
\begin{equation}
 \varepsilon=\frac1{16L^2},\quad X=BT_f^{-1},\quad
 G=I-\varepsilon\begin{pmatrix}0&X\\X^\dagger&0\end{pmatrix}.
 \label{eq:metric}
\end{equation}
The inverse fast block, rather than its largest rate, appears in the metric. This is a concrete modified-energy construction within the established hypocoercive and block-operator setting~\cite{Bouin2020,Bernard2022,Fang2024,AgrestiHussein2023}.

\begin{lemma}[Uniform sector]\label{lem:metric}
The metric in~\eqref{eq:metric} satisfies
\begin{equation}
 \frac{63}{64}I\preceq G\preceq\frac{65}{64}I,
 \qquad\cond G\le\frac{65}{63},
 \label{eq:condition}
\end{equation}
and for every nonzero $\xi$,
\begin{align}
 \Re\ip\xi{GA\xi}&>0,\nonumber\\
 |\Im\ip\xi{GA\xi}|&\le11L\Re\ip\xi{GA\xi}.
 \label{eq:sector}
\end{align}
\end{lemma}

\begin{proof}
Since $T_f\succeq I$,
$\varepsilon\norm X\le b/[16(1+b)^2]\le1/64$, proving~\eqref{eq:condition}. For $\xi=(u,w)$ put
\begin{equation}
 x=\norm{T_f^{-1/2}B^\dagger u},\quad
 y=\norm{T_f^{1/2}w},\quad z=\norm{S^{1/2}u}.
 \label{eq:xyz}
\end{equation}
The slow relative bound gives $\norm{Cu}\le q\norm{S^{1/2}u}$ because $S\preceq I$. The four blocks of the exact product are
\begin{align}
 (GA)_{11}&=S+C+\varepsilon BT_f^{-1}B^\dagger,\nonumber\\
 (GA)_{12}&=(1-\varepsilon)B-\varepsilon BT_f^{-1}K_f,\nonumber\\
 (GA)_{21}&=-B^\dagger-\varepsilon T_f^{-1}B^\dagger(S+C),\nonumber\\
 (GA)_{22}&=T_f+K_f-\varepsilon T_f^{-1}B^\dagger B.
 \label{eq:metricblocks}
\end{align}
For example, $|\langle u,Bw\rangle|\le xy$ and
$|\langle u,BT_f^{-1}K_fw\rangle|\le bxy$; the $S+C$ contribution is bounded by $b(1+q)yz$. Only inverse powers of the fast block enter these error bounds. Taking the real part yields
\begin{align}
 \Re\ip\xi{GA\xi}\ge{}&\varepsilon x^2+y^2+z^2\nonumber\\
 &-\varepsilon\{b^2y^2+(1+b)xy+b(1+q)yz\}.
 \label{eq:coercivityraw}
\end{align}
Use $(1+b)xy\le x^2/4+(1+b)^2y^2$ and $yz\le(y^2+z^2)/2$. Since $L\ge1+b$, $L\ge b(1+q)$, and $L\ge1$, the remaining coefficients of $\varepsilon x^2,y^2,z^2$ are at least $3/4,27/32,31/32$, respectively. Thus
\begin{equation}
 \Re\ip\xi{GA\xi}\ge\frac12(\varepsilon x^2+y^2+z^2)=:r_\xi>0.
 \label{eq:coercivity}
\end{equation}
Strictness follows from $S\succ0$ and $T_f\succeq I$.

For the imaginary part, the same multiplication gives
\begin{align}
 |\Im\ip\xi{GA\xi}|\le{}&qz^2+(b+\varepsilon b^2)y^2\nonumber\\
 &+[2+\varepsilon(1+b)]xy
       +\varepsilon b(1+q)yz.
 \label{eq:imaginaryraw}
\end{align}
Dividing each term by the positive diagonal form $r_\xi$ bounds their sum by
\begin{align}
 &2q+2b+2\varepsilon b^2+\frac2{\sqrt\varepsilon}\nonumber\\
 &\quad+\sqrt\varepsilon(1+b)+\varepsilon b(1+q)\nonumber\\
 &\qquad\le8L+14b+\frac7{16}\le11L.
 \label{eq:sectorconstant}
\end{align}
The last step follows from
$3L-14b-7/16=18b^2-11b+41/16>0$; its minimum is $127/144$.
\end{proof}

It follows that the numerical range of $\widetilde A=G^{1/2}AG^{-1/2}$ lies strictly in the right half-plane with half-angle at most $\arctan(11L)$. Its angular distance from the imaginary axis is at least
\begin{equation}
 \delta=\frac1{22L}.
 \label{eq:delta}
\end{equation}
The distance from zero may be arbitrarily small. None of the estimates uses its reciprocal. In the next step, this angular control bounds imaginary powers of the generator and hence the characteristic function of $\log T$.

\subsection{From a sector to the complete waiting law}\label{sec:mellin}
We include the conversion because it identifies why a uniform sector, rather than a uniform relaxation time, controls relative precision. The matrix transform is established functional calculus~\cite{BladtCampilloNielsen2014}; the scalar concentration argument is given explicitly.

\begin{lemma}[Sector-to-precision conversion]\label{lem:mellin}
Let a finite-dimensional physical no-detection generator $\cA$ be stable. Suppose a positive metric $G$ has $\cond G\le3$ and the numerical range of $G^{1/2}\cA G^{-1/2}$ lies strictly in
$|\arg z|\le\pi/2-\delta$, where $0<\delta\le1/2$. For a density preparation $\rho$ and $M=\sqrt{d\tr\rho^2}$,
\begin{equation}
 \Rprec\le288\delta^{-2}\log^2(26M/\delta).
 \label{eq:generalconversion}
\end{equation}
The density of $\log(T/t_{\rm ref})$, for any fixed $t_{\rm ref}>0$, is at most
\begin{equation}
 B_\delta=\frac{2\log(26M/\delta)+1}{\pi\delta}.
 \label{eq:generaldensity}
\end{equation}
\end{lemma}

\begin{proof}
The physical model supplies a nonnegative, normalized scalar waiting density. Its finite matrix-exponential representation suffices; a positive classical Markov representation of the quantum dynamics is not required. Since $p(t)=\ip I{\cA e^{-t\cA}\rho}$, the matrix gamma integral
\begin{equation*}
 \int_0^\infty t^{is}\cA e^{-t\cA}\,dt
 =\Gamma(1+is)\cA^{-is}
\end{equation*}
gives the exact identity
\begin{equation}
 \E T^{is}=\Gamma(1+is)\ip I{\cA^{-is}\rho}.
 \label{eq:Mellin}
\end{equation}
This uses the principal holomorphic power and includes any Jordan blocks. Multiplication by $t_{\rm ref}^{-is}$ makes~\eqref{eq:Mellin} the characteristic function $\phi(s)$ of a dimensionless logarithmic time and does not change its modulus.

The Crouzeix--Palencia spectral-set theorem~\cite{CrouzeixPalencia2017} implies
\begin{equation}
 \norm{(G^{1/2}\cA G^{-1/2})^{-is}}
 \le(1+\sqrt2)e^{(\pi/2-\delta)|s|}.
 \label{eq:CP}
\end{equation}
For each finite generator the numerical range is compact and avoids zero and the logarithm's branch cut. Applying the theorem on a slightly larger convex neighborhood and taking the neighborhood limit justifies~\eqref{eq:CP}. The modulus $|z^{-is}|=e^{s\arg z}$ depends on angle, not radius.

Use $\norm I_2\norm\rho_2=M$, the similarity factor $\sqrt{\cond G}$, and $|\Gamma(1+is)|^2=\pi|s|/\sinh(\pi|s|)$. A conservative bound is
\begin{equation}
 |\phi(s)|\le13M\sqrt{|s|}\,e^{-\delta|s|},\qquad|s|\ge1.
 \label{eq:phibound}
\end{equation}
Let
\begin{equation}
 s_0=\frac2\delta\log(26M/\delta).
 \label{eq:s0}
\end{equation}
The right-hand side of~\eqref{eq:phibound} at $s_0$ is at most $1/2$. To see this, write $B=26M/\delta$; the value is $\sqrt{2\delta\log B}/(2B)\le1/2$.

For $Y=T/\E T$, Chebyshev's inequality gives
\begin{equation}
 \Pr\left(|Y-1|>\frac1{4s_0}\right)
 \le\frac{16s_0^2}{\Rprec}.
 \label{eq:chebyshev}
\end{equation}
On the complementary event, $|s_0\log Y|\le1/3$, and hence $\cos(s_0\log Y)\ge17/18$. Using $\cos\ge-1$ elsewhere gives
\begin{equation}
 \Re\E Y^{is_0}\ge\frac{17}{18}-\frac{32s_0^2}{\Rprec}.
 \label{eq:concentrationstep}
\end{equation}
The modulus is at most $1/2$, so $\Rprec\le72s_0^2$, which is~\eqref{eq:generalconversion}.

For $s\ge s_0$, the bound in~\eqref{eq:phibound} is at most
$\tfrac12e^{-\delta(s-s_0)/2}$, using $\sqrt s\le\sqrt{s_0}e^{(s-s_0)/(2s_0)}$ and $1/(2s_0)\le\delta/2$. Its integral over $[s_0,\infty)$ is at most $1/\delta$. Combining this with $|\phi|\le1$ on $[0,s_0]$ and symmetry makes $\phi$ integrable. Fourier inversion bounds the logarithmic-time density by $(s_0+1/\delta)/\pi=B_\delta$.
\end{proof}

Substitute~\eqref{eq:delta} into Lemma~\ref{lem:mellin}. Since $288\cdot22^2=139392$, this proves~\eqref{eq:mainbound} and~\eqref{eq:Blog}--\eqref{eq:windowbound}.

To prove~\eqref{eq:acceptance}, the unnormalized accepted time law is dominated by the original law. If $\Rprec_{\mathrm{acc}}\ge16$, put $r=2/\sqrt{\Rprec_{\mathrm{acc}}}\le1/2$. Chebyshev gives accepted mass at least $3/4$ in its mean-centered interval of two standard deviations, while~\eqref{eq:windowbound} gives
\begin{equation}
 \frac{3q}{4}\le B_{\log}\log\frac{1+r}{1-r}
 \le\frac{16B_{\log}}{3\sqrt{\Rprec_{\mathrm{acc}}}}.
 \label{eq:acceptedproof}
\end{equation}
Thus $\Rprec_{\mathrm{acc}}\le[64B_{\log}/(9q)]^2\le64B_{\log}^2/q^2$. The case below $16$ is covered because $B_{\log}>1$ and $q\le1$.

\section{Other detector geometries and reset states}\label{sec:other}
The flat rank-one hypothesis allows the relative cancellation in Lemma~\ref{lem:relative}. Other useful classes admit different estimates. We state them together to keep their hypotheses visible, and give the supporting proofs in Appendix~\ref{app:general}.

Let $\cE$ now be any self-adjoint complete-dephasing operator such that $-\cE$ generates a completely positive trace-preserving semigroup and
\begin{equation}
 \cE=(\Id-\Delta)\cE(\Id-\Delta)\succeq\gamma(\Id-\Delta).
 \label{eq:generalnoise}
\end{equation}
There is no common upper damping rate. Take $\cA=i[H,\cdot]+\cE+\{F,\cdot\}/2$ with $F\succeq0$ and assume stability. The following statements use $b,M$ from~\eqref{eq:resources}. Table~\ref{tab:geometries} summarizes the sufficient conditions and their different rate dependence; stability is assumed for these complementary families.

For a diagonal effect $F$, Proposition~\ref{prop:diagonal} gives
\begin{equation}
 \Rprec\le93312(1+b)^2\log^2[468(1+b)M],
 \label{eq:diagonalbound}
\end{equation}
uniformly in all detector and upper dephasing rates. For an arbitrary coherent effect, define the positive residual budget
\begin{equation}
 \chi(F)=\min\{\norm{F-F_0}: F_0\text{ diagonal},\ 0\preceq F_0\preceq F\}.
 \label{eq:chi}
\end{equation}
Proposition~\ref{prop:residual} gives $\Rprec\le\Bprec{\ell}{M}$ with $\ell^2=(1+b)^2+\chi(F)/\gamma$. This removes the upper dephasing rate but still counts coherent residual loss. For a rank-one effect supported on two or more basis states, $\chi(F)=\norm F$; it is not the norm of the off-diagonal entries or a continuous coherence measure.

Support coverage gives a different route. Write $F=\kappa\widehat F+F_1$ with $\widehat F\succeq0$, $\norm{\widehat F}=1$, and $F_1\succeq0$. Let $\mu$ be the smallest nonzero diagonal entry of $\widehat F$. Proposition~\ref{prop:support} gives the same standard bound with
\begin{equation}
 \ell^2=(2+3b/\mu)^2+\frac{3\norm{F_1}}{\gamma\mu}.
 \label{eq:supportparameter}
\end{equation}
This is uniform in $\kappa$, and is useful for detectors with fixed, balanced support. For a flat rank-one detector, $\mu=1/d$; hence this estimate does not give Theorem~\ref{thm:main}'s dimension dependence. It does supply the qubit fallback stated above. A complementary diagonal-domination condition and its exact resource parameter are given in Proposition~\ref{prop:domination}.

\subsection*{A separate constraint from the reset spectrum}
The reset spectrum supplies a distinct, sometimes stronger constraint. If the unrecorded bulk dynamics is unital, the maximally mixed preparation has the bound $\Rprec_{I/d}\le3$. More generally,
\begin{equation}
 \rho\succeq qI/d,\quad0<q\le1
 \quad\Longrightarrow\quad\Rprec_\rho\le4/q-1.
 \label{eq:resetfloor}
\end{equation}
Proposition~\ref{prop:resetfloor} derives this from the standard equilibrium residual-life identity, with the clock formulation in Prech et al.~\cite{Prech2025}. The result has no bandwidth or detector-rate dependence. One may take $q=d\lambda_{\min}(\rho)$ when it is positive. This lower spectral floor differs from the purity factor $M$ and gives no positive-floor bound for a rank-deficient reset. For a pure bright rank-one reset, the companion identity $\cA I=\kappa P$ gives
\begin{equation}
 \E_P T=\tr(\cA^{-1}P)=d/\kappa.
 \label{eq:brightmean}
\end{equation}
This is used as a recurrence-type consistency check, in keeping with the established quantum recurrence literature~\cite{Sinkovicz2016}.

\section{Verification and reproducibility}\label{sec:verification}
The theorem is supported by the analytic arguments in Section~\ref{sec:proof}; it is not a fully Lean-verified theorem. Four supplied Lean modules verify finite-matrix identities, Gram identities, and dissipator eigenidentities conditional on scalar quadratic equations in the uniform real gauge. Root selection, spectral completeness, norm estimates, the sector construction, and the waiting-law conversion remain analytic. Appendix~\ref{app:verification} gives the exact division of scope and the recorded compilation limitations.

The package preserves the unchanged research lineage and accepted formal evidence, together with editable sources and reproducible figure code. The numerical controls check identities and finite examples; they do not prove the universal inequalities. Complete moments are evaluated from inverse generators, avoiding finite-time tail truncation. The present review's targeted checks and build record are listed separately from the archived computations.

\section{Discussion and limitations}\label{sec:discussion}
Theorem~\ref{thm:main} separates a long lifetime from a narrow relative waiting-time distribution. Under strong collective detection, a slow dissipative sector remains, and the compressed Hamiltonian is bounded in the same dissipative quadratic form. The resulting sector estimate includes late trajectories even when decay rates approach zero. This is the mechanism behind uniformity in detector strength.

The logarithmic exponent is not known to be sharp. The commuting subclass has the much stronger ceiling $2/(2-1/d)$, whereas the explicit noncommuting qubit example exceeds its commuting ceiling. Neither example establishes an asymptotically growing lower family for the flat detector. Escola et al.~\cite{Escola2009}, Sec.~4.2.1 and Appendix~A.4, give a reciprocal classical line with precision $\sum_{j=1}^d(2j-1)^{-1}=\tfrac12\log d+O(1)$. The retained weak-hopping construction approaches that benchmark in the broader diagonal-detector class; it does not establish sharpness of the present theorem. A matching flat-detector lower family and a better dependence on $h/\gamma$ remain open.

Preparation is a separate resource. The maximally mixed reset obeys the dimension-independent bound $\mathcal R\le3$, and a fixed mixed component gives~\eqref{eq:resetfloor}. By contrast, a bright pure reset can exhibit a fast-time exponential limit while rare late events control its moments. Appendix~\ref{app:zeno} makes this distinction quantitative. Its fixed-dimension strong-detector expansions cannot be exchanged freely with limits in dimension or vanishing dark-state weight.

\newpage
The main spectral calculation requires uniform complete dephasing and a flat rank-one detector. It does not establish the same dimensional scaling for higher-rank or nonflat detectors, heterogeneous dephasing, time-dependent driving, active correction, directed population cascades, or correlated ticks. Section~\ref{sec:other} gives separate sufficient conditions for some detector geometries. In a many-body family, bounded local couplings need not imply bounded total $h/\gamma$, and local dephasing need not equal $\gamma(\Id-\Delta)$. The theorem therefore gives a resource-specific ceiling, not a general prohibition of quantum clock advantages~\cite{Woods2022,Meier2025,Correlated2026}. Uniformity in $\kappa$ is understood within the stipulated Markov generator; a microscopic implementation must also satisfy the scale assumptions that justify that generator.

The explicit metric proof uses established renorming and block-operator ideas~\cite{AgrestiHussein2023,Fabiano2000}. It does not establish that no other application of those methods yields the same estimates. The source index records the remaining inaccessible theorem-level comparison with Fabiano's work; this access limitation supplies no evidence for priority.

\section*{Contributions and availability}\label{sec:contributions}
Mark Gladden directed the AbPh research program through EQP AI, set research priorities, oversaw candidate selection and iterative development, and made continuation and publication decisions. OpenAI models contributed substantively to derivations, computational controls, literature comparison, internal criticism, formalization assistance, and manuscript drafting and revision. This account does not attribute personal execution of every technical step to the named author. The supplied development reviews and the present AI scientific assessment are internal automated controls, not external human peer review.

The package includes editable sources, figure code and data, the assessment and change log, source and version indices, a claim-to-source map, the unchanged cumulative research archive, and the accepted formal evidence. The established results have been reorganized and clarified; no separately claimed scientific strengthening has been incorporated. The author acknowledges the cited researchers and the Lean and mathlib communities; citation implies neither participation nor endorsement.

\clearpage\onecolumn
\appendix
\section{Other detector geometries and reset bounds}\label{app:general}

This appendix records complementary bounds under complete dephasing.
Throughout the physical statements,
\begin{equation}\label{eq:app-physical}
 \cA=\cK+\cE+\tfrac12\{F,\cdot\},\qquad
 \cK=i[H,\cdot],\quad F\succeq0.
\end{equation}
The map $-\cE$ generates a completely positive, trace-preserving
pure-dephasing semigroup, and, in Hilbert--Schmidt space,
\begin{equation}\label{eq:app-noise}
 \cE=\cE^\dagger=Q_0\cE Q_0\succeq\gamma Q_0,
 \quad Q_0=\Id-\Delta,\quad\gamma>0.
\end{equation}
We assume stability: the spectrum of $\cA$ lies in the open right
half-plane. Let $\rho$ be any density reset, $h=\norm{\cK}$ the
Hamiltonian bandwidth, $b=h/\gamma$, and
$M=\sqrt{d\tr(\rho^2)}$. These assumptions ensure a normalized,
nonnegative complete first-detection law. Hilbert--Schmidt positivity
of $\cE$ alone would not ensure this physical interpretation.

For convenience write
\begin{equation}\label{eq:app-common-bound}
 \mathcal B(L,M)=139392L^2\log^2(572LM).
\end{equation}
Lemma~\ref{lem:mellin} gives $\Rprec\le\mathcal B(L,M)$ whenever
$\operatorname{cond}(G)\le65/63$ and the numerical range in the metric
$G$ is strictly accretive with sector ratio at most $11L$.
Indeed its angular margin can be taken as $\delta=1/(22L)$, and
$288\delta^{-2}\log^2(26M/\delta)$ is exactly
\eqref{eq:app-common-bound}. This conversion uses the established
numerical-range calculus and matrix fractional-moment identity
\cite{CrouzeixPalencia2017,BladtCampilloNielsen2014}; the remaining
work below supplies the physical sector estimates. No upper
microscopic damping rate or lower transport gap is imposed.

\begin{table}[htbp]
\caption{Sufficient detector conditions in this appendix. Stability is assumed in every row. All rows retain the common resources $b=h/\gamma$ and $M$. Theorem~\ref{thm:main}, by contrast, proves stability for its flat rank-one model with uniform dephasing. These conditions are not a classification.}\label{tab:geometries}
\centering\small
\begin{tabularx}{\textwidth}{@{}p{0.23\textwidth}p{0.31\textwidth}X@{}}
\toprule
Detector condition & Resource remaining in the bound & Relation to flat rank one\\
\midrule
Diagonal $F$ & $h/\gamma$; no upper detector or dephasing rate. & A coherent flat rank-one effect is not diagonal.\\
Positive diagonal part plus residual & $\chi(F)/\gamma$ in addition to $h/\gamma$. & $\chi(\kappa P)=\kappa$ for coherent rank one; the bound retains $\kappa$.\\
Normalized support coverage & $\mu>0$ and the residual $\norm{F_1}/\gamma$; uniform in the overall scale $\kappa$. & $\mu=1/d$ for a flat detector, so this bound loses the desired dimension dependence.\\
Diagonal domination & Fixed $\theta>0$ and the residual budget; uniform in the scale of $F_g$. & Coherent rank one on multiple basis states has no positive domination constant $\theta$.\\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Stiff damping and a positive residual}

\begin{lemma}[A block-preserving dissipative part]\label{lem:app-residual-metric}
On a finite-dimensional Hilbert space, let $P_0$ be an orthogonal
projection and put $Q_0=\Id-P_0$. Suppose
\begin{gather*}
 \cA=D+\cK+V,\quad D=D^\dagger\succeq0,\quad [D,P_0]=0,\\
 Q_0DQ_0\succeq\gamma Q_0,\\
 \cK^\dagger=-\cK,\quad P_0\cK P_0=0,\quad\norm{\cK}\le h,\\
 V=V^\dagger\succeq0,\quad\norm V\le\kappa.
\end{gather*}
Assume $\gamma>0$ and $\cA$ stable. Put
$a^2=(1+h/\gamma)^2+\kappa/\gamma$.
There exists $G>0$ with $\operatorname{cond}(G)\le65/63$ such that,
for every nonzero $v$,
\begin{gather}\label{eq:app-sector}
 \Re\ip{v}{G\cA v}>0,\qquad
 |\Im\ip{v}{G\cA v}|\le11a\Re\ip{v}{G\cA v}.
\end{gather}
\end{lemma}

\begin{proof}
Divide the operators by $\gamma$, writing $b=h/\gamma$ and
$c=\kappa/\gamma$. Retain in $P\le P_0$ only eigenvectors of
$P_0DP_0$ with eigenvalues at most one. Since $D$ preserves $P_0$,
the resulting decomposition has
\begin{equation*}
 D=\begin{pmatrix}S&0\\0&D_{\mathrm f}\end{pmatrix},\quad
 0\preceq S\preceq I,\quad D_{\mathrm f}\succeq I,
 \qquad
 \cK=\begin{pmatrix}0&B\\-B^\dagger&K_{\mathrm f}\end{pmatrix}.
\end{equation*}
In particular $P\cK P=0$ and
$\norm B,\norm{K_{\mathrm f}}\le b$. Define
\begin{equation}\label{eq:app-metric}
 \epsilon=\frac1{16a^2},\quad X=BD_{\mathrm f}^{-1},\quad
 G=I-\epsilon\begin{pmatrix}0&X\\X^\dagger&0\end{pmatrix}.
\end{equation}
The estimate $\epsilon\norm X\le\epsilon b\le1/64$ proves the
condition-number bound. For $v=(u,w)$ set
\begin{gather*}
 x=\norm{D_{\mathrm f}^{-1/2}B^{\dagger}u},\quad
 y=\norm{D_{\mathrm f}^{1/2}w},\\
 z=\norm{S^{1/2}u},\quad t=\norm{V^{1/2}v}.
\end{gather*}
Block multiplication gives
\begin{align}
 \Re\ip{v}{G(D+\cK)v}
 &\ge\epsilon x^2+y^2+z^2-\epsilon b^2y^2\notag\\
 &\quad-\epsilon(1+b)xy-\epsilon byz.
 \label{eq:app-residual-real}
\end{align}
Here, for example,
$|\ip{u}{Bw}|\le xy$,
$|\ip{u}{BD_{\mathrm f}^{-1}K_{\mathrm f}w}|\le bxy$,
and $|\ip{Xw}{Su}|\le byz$ use only
$D_{\mathrm f}\succeq I$ and $S\preceq I$.
If $J=\left(\begin{smallmatrix}0&X\\X^\dagger&0\end{smallmatrix}\right)$,
then $\norm{Jv}^2\le x^2+b^2y^2$. Positivity of $V$ therefore yields
\begin{align}\label{eq:app-positive-error}
 \Re\ip{v}{GVv}
 &\ge t^2-\epsilon\sqrt c\sqrt{x^2+b^2y^2}\,t\notag\\
 &\ge\tfrac12t^2-\tfrac12c\epsilon^2(x^2+b^2y^2).
\end{align}
This term cannot be discarded merely because $V$ is positive.
Use
\begin{align*}
 \epsilon(1+b)xy&\le\tfrac14\epsilon x^2
                    +\epsilon(1+b)^2y^2,\\
 \epsilon byz&\le\tfrac14z^2+\epsilon^2b^2y^2.
\end{align*}
The coefficient of $\epsilon x^2$ is at least $23/32$;
the coefficient of $y^2$ is at least
$1-1/8-1/4096-1/2048>1/2$. The other two coefficients are at
least $3/4$ and $1/2$. Thus
\begin{equation}\label{eq:app-residual-r}
 \Re\ip{v}{G\cA v}\ge
 r:=\tfrac12(\epsilon x^2+y^2+z^2+t^2).
\end{equation}
The imaginary part is bounded by
\begin{align*}
 &(b+\epsilon b^2)y^2+[2+\epsilon(1+b)]xy\\
 &\hspace{12mm}+\epsilon byz+\epsilon\sqrt c(x+by)t.
\end{align*}
Relative to $r$, its coefficient is at most
\begin{align*}
 C={}&2b+2\epsilon b^2
 +\frac{2+\epsilon(1+b)}{\sqrt\epsilon}\\
 &+\epsilon b+\sqrt{\epsilon c}+\epsilon b\sqrt c.
\end{align*}
Since $a\ge1$, $b\le a$, and
\begin{gather*}
 \frac{2+\epsilon(1+b)}{\sqrt\epsilon}\le\frac{33}4a,
 \quad 2\epsilon b^2\le\frac18,\quad\epsilon b\le\frac1{64},\\
 \sqrt{\epsilon c}\le\frac14,\qquad
 \epsilon b\sqrt c\le\frac1{32},
\end{gather*}
we have $C\le(683/64)a<11a$. If $r=0$, then
$w=0$, $B^{\dagger}u=0$, $Su=0$, and $Vv=0$, so $\cA v=0$.
Stability excludes a nonzero such vector. This proves
\eqref{eq:app-sector} without a lower bound on a slow eigenvalue.
\end{proof}

\begin{proposition}[Positive-residual detector bound]\label{prop:residual}
Under \eqref{eq:app-physical}--\eqref{eq:app-noise}, let
$F=F_0+F_1$, where $F_0\succeq0$ is diagonal and $F_1\succeq0$.
Then
\begin{equation*}
 \Rprec\le\mathcal B(L,M),\qquad
 L^2=(1+b)^2+\norm{F_1}/\gamma.
\end{equation*}
\end{proposition}

\begin{proof}
Apply Lemma~\ref{lem:app-residual-metric} with
$P_0=\Delta$, $D=\cE+\{F_0,\cdot\}/2$, and
$V=\{F_1,\cdot\}/2$. An anticommutator with a positive effect is
positive in Hilbert--Schmidt space and has norm $\norm{F_1}$.
The diagonal effect preserves the population/coherence split, and
$\Delta\cK\Delta=0$. Lemma~\ref{lem:mellin} completes the proof.
\end{proof}
Empty blocks in the preceding argument have their usual zero-dimensional meaning.
The choice $F_0=0$ is always available. Optimizing the residual gives
$\chi(F)=\min\{\norm{F-D}:D\text{ diagonal},\ 0\preceq D\preceq F\}$.
Its minimum exists by compactness. For a rank-one effect supported on
at least two basis vectors, every feasible $D$ vanishes, so
$\chi(F)=\norm F$. This budget is not the norm of the off-diagonal
entries, and does not remove the absolute rate of a flat detector.

\subsection{The sharper diagonal-detector constants}

\begin{proposition}[Diagonal effects]\label{prop:diagonal}
If $F$ is diagonal, then
\begin{equation}\label{eq:app-diagonal-bound}
 \Rprec\le93312(1+b)^2\log^2[468(1+b)M].
\end{equation}
There is no upper bound on the dephasing or detector rates.
\end{proposition}

\begin{proof}
Use the same cutoff for $D=\cE+\{F,\cdot\}/2$, but with no residual
$V$, put $a=1+b$ and increase the metric parameter to
$\epsilon=1/(8a^2)$. Then
$31I/32\preceq G\preceq33I/32$.
The first two error terms in \eqref{eq:app-residual-real} obey
\begin{equation*}
 \epsilon b^2y^2\le\tfrac18y^2,\qquad
 \epsilon axy\le\tfrac14\epsilon x^2+\tfrac18y^2.
\end{equation*}
The last obeys
$\epsilon byz\le z^2/2+\epsilon^2b^2y^2/2$.
Consequently $\Re\ip{v}{G\cA v}\ge
(\epsilon x^2+y^2+z^2)/2=:r$.
The imaginary-part coefficient relative to $r$ is
\begin{equation*}
 2b+2\epsilon b^2+\frac{2+\epsilon a}{\sqrt\epsilon}
 +\epsilon b<9a,
\end{equation*}
since $\epsilon a\le1/8$, $\epsilon b^2\le1/8$, and
$\epsilon b\le1/32$. Vanishing of $r$ again implies
$\cA v=0$. Thus the numerical range is strictly accretive,
$\operatorname{cond}(G)\le33/31<3$, and its angular margin is
at least $1/(18a)$. Lemma~\ref{lem:mellin} yields
\eqref{eq:app-diagonal-bound}. Strongly damped populations were moved
to the fast subspace only for the proof; the physical model was
unchanged.
\end{proof}

\subsection{Coverage of the detector support}

\begin{proposition}[Support coverage]\label{prop:support}
Write $F=\kappa\widehat F+F_1$, with $\widehat F,F_1\succeq0$,
$\norm{\widehat F}=1$, and $\kappa>0$. Let
\begin{equation*}
 \mathcal I=\{i:\widehat F_{ii}>0\},\qquad
 \mu=\min_{i\in\mathcal I}\widehat F_{ii},\qquad
 c=\norm{F_1}/\gamma.
\end{equation*}
Then, for every $\kappa>0$,
\begin{equation}\label{eq:app-support-bound}
 \Rprec\le\mathcal B(L,M),\qquad
 L^2=(2+3b/\mu)^2+3c/\mu.
\end{equation}
\end{proposition}

\begin{proof}
Set $\widehat V=\{\widehat F,\cdot\}/2$ and
$D_\kappa=\cE+\kappa\widehat V$. The kernel is exactly the span
of the diagonal matrix units $|i\rangle\langle i|$ with
$i\notin\mathcal I$: dephasing forces a kernel element to be
diagonal, and on diagonal $U$ the loss form is
$\sum_i\widehat F_{ii}|U_{ii}|^2$. Positivity also forces every
zero-diagonal row and column of $\widehat F$ to vanish.
Let $P$ project onto this kernel and $Q=\Id-P$.
Then $[D_\kappa,P]=0$ and $P\cK P=0$.

For $X\in\operatorname{ran}Q$, write $X=U+W$, where $U$ is
diagonal and supported on $\mathcal I$, and $W=Q_0X$.
The map
\begin{equation*}
 J_0(X)=2^{-1/2}(\widehat F^{1/2}X,X\widehat F^{1/2})
\end{equation*}
has norm one. With $y=\norm W_{\HS}$ and
$t=\norm{J_0(X)}$, the triangle inequality gives
$\sqrt\mu\norm U_{\HS}\le t+y$. Since $0<\mu\le1$,
\begin{equation*}
 \mu\norm X_{\HS}^2
 \le2t^2+(2+\mu)y^2\le3(t^2+y^2).
\end{equation*}
Therefore
$\cE+\gamma\widehat V\succeq(\gamma\mu/3)Q$.
For $\kappa\ge\gamma$ this remains a floor for $D_\kappa$;
Lemma~\ref{lem:app-residual-metric} applied with microscopic scale
$\gamma\mu/3$ and residual $\{F_1,\cdot\}/2$ gives sector
parameter squared
$(1+3b/\mu)^2+3c/\mu\le L^2$.
For $0<\kappa\le\gamma$, Proposition~\ref{prop:residual} with
$F_0=0$ gives parameter squared at most
$(1+b)^2+1+c\le L^2$. Monotonicity of $\mathcal B$ proves
\eqref{eq:app-support-bound}.
\end{proof}
For a flat rank-one qubit effect, $\mu=1/2$ and $F_1=0$,
so $L=2+6b$. This supplies the two-dimensional case separately
from Lemma~\ref{lem:slow}. In dimension $d$, a fully delocalized
rank-one detector instead has $\mu=1/d$; its general support bound
loses dimension factors. Theorem~\ref{thm:main} avoids precisely
that loss under uniform dephasing.

\subsection{Domination of the detector's diagonal}

\begin{proposition}[Diagonal domination]\label{prop:domination}
Suppose $F=F_g+F_1$, $F_g,F_1\succeq0$, and
$F_g\succeq\theta\Delta(F_g)$ for $0<\theta\le1$. Set
\begin{gather*}
 \eta=1-\sqrt{1-\theta},\qquad c=\norm{F_1}/\gamma,\\
 a_0=1+b+\theta^{-1/2},\qquad
 L=\frac{\sqrt{a_0^2+\eta c}}{\eta}.
\end{gather*}
Then $\Rprec\le\mathcal B(L,M)$. In particular $F_1=0$ removes
the absolute detector-rate budget at fixed $\theta$.
\end{proposition}

\begin{proof}
Scale the generator by $\gamma$, use residual
$V=\{F_1,\cdot\}/(2\gamma)$, and put
$D=\cE/\gamma+\{F_g,\cdot\}/(2\gamma)$.
Retain in $P\le\Delta$ the population coordinates with
$(F_g)_{ii}\le\gamma/\theta$. In the $P,Q$ decomposition,
\begin{equation*}
 D=\begin{pmatrix}S&C\\C^\dagger&D_{\mathrm f}\end{pmatrix},\quad
 0\preceq S\preceq sI,\quad s=\theta^{-1},\quad
 D_{\mathrm f}\succeq I.
\end{equation*}
The last inequality follows because discarded populations have
$\theta(F_g)_{ii}/\gamma>1$ and the original off-diagonals have
dephasing at least one. The anticommutator comparison also gives
$D\succeq\theta\operatorname{diag}(S,0)$; its Schur complement is
\begin{equation*}
 CD_{\mathrm f}^{-1}C^\dagger\preceq(1-\theta)S.
\end{equation*}
Hence $D\succeq\eta\operatorname{diag}(S,D_{\mathrm f})$.
The slow skew block still vanishes because $P\le\Delta$.

For clarity, the metric estimate for this non-block-preserving $D$
is as follows. Put $a^2=(1+b+\sqrt s)^2+\eta c$,
$\epsilon=\eta/(16a^2)$, and use \eqref{eq:app-metric} with this
$\epsilon$ and the actual $D_{\mathrm f}$. Define $x,y,z,t$ as
before. The Schur inequality $CD_{\mathrm f}^{-1}C^\dagger\preceq S$
bounds the four terms from $JD$ by
$xz$, $xy$, $b\sqrt s\,yz$, and $b\sqrt s\,y^2$.
Combining these with the skew block and \eqref{eq:app-positive-error}
gives
\begin{align*}
 \Re\ip{v}{G\cA v}\ge{}&\epsilon x^2+\eta(y^2+z^2)+\tfrac12t^2\\
 &-\epsilon\bigl[xz+(1+b)xy+b\sqrt s\,yz\\
 &\hspace{20mm}+(b^2+b\sqrt s)y^2\bigr]\\
 &-\tfrac12c\epsilon^2(x^2+b^2y^2).
\end{align*}
Use $\epsilon xz\le\epsilon x^2/8+2\epsilon z^2$,
$\epsilon(1+b)xy\le\epsilon x^2/8+2\epsilon(1+b)^2y^2$,
and $yz\le(y^2+z^2)/2$. The scalar bounds
\begin{gather*}
 2(1+b)^2+b^2+\tfrac32b\sqrt s\le3a_0^2,\\
 2+\tfrac12b\sqrt s\le2a_0^2,\qquad
 \epsilon a_0^2\le\eta/16,\quad c\epsilon\le1/16
\end{gather*}
show that the coefficients of
$\epsilon x^2$, $\eta y^2$, $\eta z^2$, and $t^2$ are at least
$23/32$, $415/512$, $7/8$, and $1/2$, respectively. Thus
\begin{equation*}
 \Re\ip{v}{G\cA v}\ge
 r:=\tfrac12(\epsilon x^2+\eta y^2+\eta z^2+t^2).
\end{equation*}
The imaginary part is bounded by
\begin{align*}
 &[b+\epsilon(b^2+b\sqrt s)]y^2+[2+\epsilon(1+b)]xy\\
 &\qquad+\epsilon xz+\epsilon b\sqrt s\,yz
       +\epsilon\sqrt c(x+by)t.
\end{align*}
Its coefficient relative to $r$ is
\begin{align*}
 C_\eta={}&\frac{2[b+\epsilon(b^2+b\sqrt s)]}{\eta}
 +\frac{2+\epsilon(1+b)}{\sqrt{\epsilon\eta}}\\
 &+\sqrt{\epsilon/\eta}
  +\frac{\epsilon b\sqrt s}{\eta}
  +\sqrt{\epsilon c}+\epsilon b\sqrt{c/\eta}.
\end{align*}
The leading terms are $(2b+8a)/\eta$. The six remaining
contributions are bounded by $1/8,1/4,1/4,1/64,1/4,1/16$;
their sum is $61/64$. As $a\ge1$ and $b\le a$,
$C_\eta\le11a/\eta=11L$. Also $\epsilon b\le1/64$.
If $r=0$, the Schur inequality implies $C^{\dagger}u=0$ in addition
to $w=0$, $Su=B^{\dagger}u=0$, and $Vv=0$; hence $\cA v=0$.
Stability and Lemma~\ref{lem:mellin} finish the proof.
\end{proof}
A coherent rank-one effect has $\theta=0$ on its nontrivial
coordinate support, so this proposition does not imply
Theorem~\ref{thm:main}. Conversely, diagonal domination can remain
uniform for effects whose normalized support coverage tends to zero.
Both are sufficient geometric conditions, not a classification.

\subsection{A reset floor independent of dynamical rates}

The following observation applies more broadly than the dephasing
model. Its scalar ingredient is the standard equilibrium
residual-life identity; see Prech et al., Appendix~C,
Eqs.~(83) and (85)~\cite{Prech2025}.

\begin{proposition}[Positive reference reset]\label{prop:resetfloor}
Let $-\cA$ generate a stable, finite-dimensional completely positive
trace-decreasing no-detection semigroup. Suppose a density matrix
$\sigma$ satisfies $Z=\cA\sigma\succeq0$ and
$\alpha=\tr Z>0$. Then $\Rprec_\sigma\le3$.
If $\rho\succeq q\sigma$ for $0<q\le1$, then
\begin{equation}\label{eq:app-reset-floor}
 \Rprec_\rho\le4/q-1.
\end{equation}
For unital unrecorded bulk evolution, $\sigma=I/d$ qualifies.
\end{proposition}

\begin{proof}
Let $\tau$ have the complete waiting law from $\rho_Z=Z/\alpha$.
Commutation of $\cA$ with its exponential gives
\begin{equation*}
 p_\sigma(t)=\tr(\cA e^{-\cA t}\sigma)
 =\alpha\Pr(\tau>t),\qquad\alpha\E\tau=1.
\end{equation*}
Thus
\begin{equation*}
 \E T_\sigma=\frac{\E\tau^2}{2\E\tau},\qquad
 \E T_\sigma^2=\frac{\E\tau^3}{3\E\tau}.
\end{equation*}
Cauchy--Schwarz, $(\E\tau^2)^2\le\E\tau\,\E\tau^3$,
implies $\Var T_\sigma\ge(\E T_\sigma)^2/3$.
For $q<1$, write $\rho=q\sigma+(1-q)\zeta$.
The law is the same mixture. If its mean is $m$ and the
$\sigma$ component has mean $m_0$, the mixture variance satisfies
\begin{align*}
 \Var T_\rho
 &\ge\frac q3m_0^2+\frac q{1-q}(m_0-m)^2\\
 &\ge\frac q{4-q}m^2.
\end{align*}
The last inequality is a square completion with minimum at
$m_0=3m/(4-q)$. The case $q=1$ is the preceding result.
For a unital bulk generator, $\cA I=F$, so $Z=F/d\succeq0$.
\end{proof}
Consequently $q=d\lambda_{\min}(\rho)$ is available whenever it
is positive. This is a fixed mixed component of the reset, distinct
from the purity factor $M$. The argument identifies a familiar
residual-life law and does not assert saturation by the restricted
finite-dimensional quantum models.

\section{Strong-detector moments and a finite-rate certificate}\label{app:zeno}
This appendix gives fixed-dimension asymptotics and explicit finite-rate error bounds for constant-diagonal projections of any rank. These do not constitute a higher-rank version of Theorem~\ref{thm:main}.

Let $P$ be a rank-$r$ orthogonal projection with $\Delta(P)=aI$, $a=r/d\in(0,1)$, and put $\Pi=I-P$, $\alpha=\gamma a$. Use uniform dephasing and $F=\kappa P$. Here $H$ need not commute with $P$. Let $\mathsf P(X)=\Pi X\Pi$ and $\mathsf Q=\Id-\mathsf P$. On the dark Hilbert space, $R_j=\Pi|j\rangle\langle j|\Pi$ obey
\begin{equation}
 \sum_jR_j=\Pi,\qquad\sum_jR_j^2=(1-a)\Pi.
 \label{eq:darkjumps}
\end{equation}
The compressed generator is
\begin{equation}
 A_Z=i[\Pi H\Pi,\cdot]+\gamma\Id-\gamma\sum_jR_j(\cdot)R_j
     =\alpha\Id-\mathcal L_{\rm TP},
 \label{eq:AZ}
\end{equation}
where $\mathcal L_{\rm TP}$ is trace-preserving Lindblad dynamics with Hermitian jumps $\sqrt\gamma R_j$. Hence $A_Z$ has accretive floor $\alpha$ and
$\tr(A_Z^{-n}X)=\alpha^{-n}\tr X$.

\begin{proposition}[Full fixed-dimension limit]\label{prop:zeno}
Fix $d,H,\gamma,P,\rho$ and let $w=\tr(\Pi\rho)$. As $\kappa\to\infty$, for each fixed positive integer $n$,
\begin{equation}
 \E T_\kappa^n\longrightarrow\frac{n!w}{\alpha^n},\qquad
 T_\kappa\Rightarrow(1-w)\delta_0+w\Exp(\alpha).
 \label{eq:zenolimit}
\end{equation}
For $w>0$, $\Rprec_\kappa\to w/(2-w)$. For a bright preparation $\rho=P\rho P$,
\begin{align}
 \E T_\kappa&=\frac1{a\kappa}+O(\kappa^{-2}),\nonumber\\
 \E T_\kappa^n&=\frac{n!\gamma(1-a)}{\kappa\alpha^n}
                    +O(\kappa^{-2}),\qquad n\ge2,\label{eq:brightallmoments}\\
 \Rprec_\kappa&=\frac{\gamma}{2(1-a)\kappa}+O(\kappa^{-2}).\nonumber
\end{align}
\end{proposition}

\begin{proof}
For $V=\{P,\cdot\}/2$ and $B=i[H,\cdot]+\gamma(\Id-\Delta)$, the exact block form is
\begin{equation}
 \cA_\kappa=
 \begin{pmatrix}A_Z&B_{PQ}\\B_{QP}&\kappa V_Q+B_{QQ}\end{pmatrix},
 \qquad V_Q\succeq\tfrac12\Id.
 \label{eq:Zenoblocks}
\end{equation}
The fast inverse tends to zero and the Schur complement tends to $A_Z$. Thus $\cA_\kappa^{-1}\to\mathsf P A_Z^{-1}\mathsf P$ in operator norm. Taking fixed powers and using~\eqref{eq:moments} proves the moment limits. The same block inversion for $s+\cA_\kappa$, $s>0$, gives the Laplace transform limit $(1-w)+w\alpha/(s+\alpha)$.

For a bright preparation put $Y=\Pi\Delta(\rho)\Pi$, so $\tr Y=1-a$. Since $V_Q^{-1}\rho=\rho$ and $\mathsf P B\rho=-\gamma Y$, the first-order inverse expansion is
\begin{equation}
 \cA_\kappa^{-1}\rho=
 \kappa^{-1}[\rho+\gamma A_Z^{-1}Y]+O(\kappa^{-2}).
 \label{eq:brightinverse}
\end{equation}
Tracing gives the first moment. Repeated application of the limiting dark inverse gives the higher moments; the bright term needs another fast inverse and contributes only at order $\kappa^{-2}$. The precision expansion follows from the positive leading second moment. Finally $\Pr(\kappa T_\kappa>s)=\tr e^{-s(V+B/\kappa)}\rho\to e^{-s}$, which establishes the weak fast-time limit used in~\eqref{eq:brighttail}.
\end{proof}

For a quantitative version set $g_* =\gamma+h$ and suppose $\kappa\ge4g_*^2/\alpha$. Let
\begin{equation}
 d_\kappa=\frac{4(1+g_*/\alpha)^2}{\kappa},\qquad
 \mathcal L=\mathsf P A_Z^{-1}\mathsf P.
 \label{eq:errorkappa}
\end{equation}
Then
\begin{equation}
 \norm{\cA_\kappa^{-1}-\mathcal L}\le d_\kappa.
 \label{eq:inversecertificate}
\end{equation}
To expose the constant, write
\[
 R_\kappa=(\kappa V_Q+B_{QQ})^{-1},\qquad
 S_\kappa=A_Z-B_{PQ}R_\kappa B_{QP}.
\]
The fast accretive floor and the threshold on $\kappa$ give
\begin{align}
 \norm{R_\kappa}&\le2/\kappa,&
 \norm{S_\kappa^{-1}}&\le2/\alpha,&
 \norm{S_\kappa^{-1}-A_Z^{-1}}&\le\frac{4g_*^2}{\kappa\alpha^2}.
 \label{eq:schurcertificate}
\end{align}
Each off-diagonal inverse block has norm at most $4g_*/(\kappa\alpha)$. The lower-right block has norm at most
$2/\kappa+8g_*^2/(\kappa^2\alpha)\le4/\kappa$.
Summing the four embedded block errors gives $4(1+g_*/\alpha)^2/\kappa=d_\kappa$. Telescoping powers gives
\begin{equation}
 \left|\E T_\kappa^n-\frac{n!w}{\alpha^n}\right|
 \le n!M n d_\kappa(\alpha^{-1}+d_\kappa)^{n-1}.
 \label{eq:momentcertificate}
\end{equation}
For $n=2$, the sharper right-hand side is $2M d_\kappa(2/\alpha+d_\kappa)$. With $e=\alpha d_\kappa$, these imply
\begin{equation}
 \Rprec_\kappa\le
 \frac{(w+Me)^2}{2w-2Me(2+e)-(w+Me)^2}
 \label{eq:precisioncertificate}
\end{equation}
whenever the denominator is positive. For a dark reset, the sufficient condition $\kappa\ge64M(g_*+\alpha)^2/\alpha$ yields $\Rprec_\kappa\le289/157<2$. Indeed the threshold implies $Me\le1/16$ and $e\le1/16$, so the last ratio is at most $(17/16)^2/(157/256)$.

These estimates display their dimension dependence. For a pure dark reset and a flat rank-one detector, the sufficient rate threshold grows as $d^{3/2}$ at fixed bandwidth-to-dephasing ratio. They do not close the intermediate-rate region uniformly in dimension. Theorem~\ref{thm:main} supplies that conclusion for rank one by a different argument. Fixed-$w$ expansions must not be used for arbitrary sequences $w=w_\kappa\to0$; the finite-rate inequality can be used when its stated conditions hold.

\clearpage
\section{Analytic, formal, and computational verification}\label{app:verification}
The analytic arguments in Sections~\ref{sec:proof} and~\ref{sec:other} and the appendices establish the stated results within their hypotheses. The supplied formal companion verifies a deliberately smaller mathematical scope. It contains four accepted Lean modules for actual finite complex matrices in the uniform real gauge:

\begin{table}[htbp]
\caption{Accepted formal scope. All other proof joins remain analytic. Full declaration names and unchanged evidence are indexed in the companion.}\label{tab:lean}
\centering\small
\begin{tabularx}{\textwidth}{@{}p{0.28\textwidth}X@{}}
\toprule
Module suffix & Verified content\\
\midrule
\texttt{Flat\-Projection} & Flat projection, pinching, zero-sum sandwich, and adjoint laws.\\
\texttt{Slow\-Commutators} & Eqs.~\eqref{eq:commutatorstandard}, \eqref{eq:commutatorscalar}, and the trace form with $H-H^T$ for arbitrary complex $H$.\\
\texttt{Slow\-Gram} & Entry-sum Hilbert--Schmidt Gram and orthogonality identities; $g\ge1-2/d$ and $z_0\ge1-1/d$.\\
\texttt{Slow\-Eigenoperators} & Actual dissipator eigenidentities conditional on the displayed scalar coefficient quadratics.\\
\bottomrule
\end{tabularx}
\end{table}

The eigenoperator modules do not construct or select the smaller roots, prove their ordering or intervals, or classify an arbitrary quadratic solution as slow. The Gram module uses an explicit sesquilinear entry sum, not an inappropriate default matrix norm. No desired matrix identity is assumed as a certificate premise.

Lean does not cover the arbitrary-phase gauge reduction, complete slow-space dimension and min--max argument, strict accretivity and stability, the relative $6b$ operator bound, the metric and sector estimate, the numerical-range/Mellin conversion, full waiting-law moments, or the final precision theorem. Those are written analytic arguments, not missing arguments inferred from an absence of formalization. The companion also certifies neither physical feasibility nor scientific priority.

The supplied accepted cold compilation used Lean 4.35.0-rc4 and mathlib, compiled all four case modules with no reused case objects, and recorded 13 axiom reports containing only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. The sources, output objects, compiler logs, configuration hashes, and joined scope review are preserved unchanged. Neither the initial manuscript preparation nor the present review reran Lean. The original \texttt{lean-toolchain}, Lake project file, and \texttt{lake-manifest.json} are absent from the supplied packet. Recorded configuration hashes do not reconstruct the exact build; those files are needed for an independent rebuild.

The retained scientific computations include 72 physical sector checks and a separately assembled 217-case sector audit; 14 selected high-precision extreme-rate checks; 32 spectral reconstructions; 200 complete first-two-moment solves; and 36 phase-gauge comparisons. Across the 289 sector cases, the smallest normalized coercivity was approximately $0.879$, above the proved $1/2$, and the largest metric condition number was approximately $1.0111$, below $65/63$. These finite checks support implementation consistency and do not prove universal inequalities. Moments were obtained from inverse generators, not finite-time trajectory truncation:
\begin{equation}
 \E T^n=n!\,\tr(\cA^{-n}\rho),\qquad n\ge1.
 \label{eq:moments}
\end{equation}
An earlier blinded automated assessment covered only the original work and its first extension (Original+DRE1); it did not evaluate the complete DRE4 lineage.

The source also retains an early qubit basis degeneracy and its correction: the slow-family argument is restricted to $d\ge3$ and the independent support bound handles $d=2$. The companion distinguishes the original saved computations, the initial manuscript-preparation recheck, and the targeted checks performed during the present review. None substitutes for the analytic proof.

\setlength{\bibsep}{2pt plus 0.5pt minus 0.5pt}
\bibliographystyle{unsrtnat}
\bibliography{references}

\begin{thebibliography}{22}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Woods et~al.(2022)Woods, Silva, P{\"u}tz, Stupar, and
  Renner]{Woods2022}
Mischa~P. Woods, Ralph Silva, Gilles P{\"u}tz, Sandra Stupar, and Renato
  Renner.
\newblock Quantum clocks are more accurate than classical ones.
\newblock \emph{PRX Quantum}, 3:\penalty0 010319, 2022.
\newblock \doi{10.1103/PRXQuantum.3.010319}.
\newblock URL \url{https://arxiv.org/abs/1806.00491v3}.
\newblock Preprint title: Quantum clocks are more precise than classical ones.

\bibitem[Meier et~al.(2025)Meier, Minoguchi, Sundelin, Apollaro, Erker,
  Gasparinetti, and Huber]{Meier2025}
Florian Meier, Yuri Minoguchi, Simon Sundelin, Tony J.~G. Apollaro, Paul Erker,
  Simone Gasparinetti, and Marcus Huber.
\newblock Precision is not limited by the second law of thermodynamics.
\newblock \emph{Nature Physics}, 21\penalty0 (7):\penalty0 1147--1152, 2025.
\newblock \doi{10.1038/s41567-025-02929-2}.
\newblock URL \url{https://arxiv.org/abs/2407.07948v1}.

\bibitem[Meier et~al.(2023)Meier, Schwarzhans, Erker, and Huber]{Meier2023}
Florian Meier, Emanuel Schwarzhans, Paul Erker, and Marcus Huber.
\newblock Fundamental accuracy-resolution trade-off for timekeeping devices.
\newblock \emph{Physical Review Letters}, 131:\penalty0 220201, 2023.
\newblock \doi{10.1103/PhysRevLett.131.220201}.
\newblock URL \url{https://arxiv.org/abs/2301.05173v3}.

\bibitem[Nelmes et~al.(2026)Nelmes, Schwarzhans, Apollaro, Spiller, and
  D'Amico]{Nelmes2026}
Chad~C. Nelmes, Emanuel Schwarzhans, Tony J.~G. Apollaro, Timothy~P. Spiller,
  and Irene D'Amico.
\newblock Approaching the limit of quantum clock precision, 2026.
\newblock URL \url{https://arxiv.org/abs/2604.22704v1}.
\newblock Inspected arXiv version 1; accepted in Physical Review Research, 3
  November 2026.

\bibitem[{Pour Tak Dost} and Woods(2023)]{PourTakDostWoods2023}
Arman {Pour Tak Dost} and Mischa~P. Woods.
\newblock Quantum advantages in timekeeping: dimensional advantage, entropic
  advantage and how to realise them via {Berry} phases and ultra-regular
  spontaneous emission, 2023.
\newblock URL \url{https://arxiv.org/abs/2303.10029v1}.
\newblock Version 1, 17 March 2023.

\bibitem[Celardo et~al.(2014)Celardo, Poli, Lussardi, and
  Borgonovi]{Celardo2014}
G.~Luca Celardo, Paolo Poli, Luca Lussardi, and Fausto Borgonovi.
\newblock Cooperative robustness to dephasing: Single-exciton superradiance in
  a nanoscale ring to model natural light-harvesting systems.
\newblock \emph{Physical Review B}, 90:\penalty0 085142, 2014.
\newblock \doi{10.1103/PhysRevB.90.085142}.
\newblock URL \url{https://arxiv.org/abs/1403.5660v3}.

\bibitem[Crouzeix and Palencia(2017)]{CrouzeixPalencia2017}
Michel Crouzeix and Cesar Palencia.
\newblock The numerical range is a {$(1+\sqrt{2})$}-spectral set.
\newblock \emph{SIAM Journal on Matrix Analysis and Applications}, 38\penalty0
  (2):\penalty0 649--655, 2017.
\newblock \doi{10.1137/17M1116672}.
\newblock URL \url{https://arxiv.org/abs/1702.00668v1}.

\bibitem[Bladt et~al.(2014)Bladt, {Campillo Navarro}, and
  Nielsen]{BladtCampilloNielsen2014}
Mogens Bladt, Azucena {Campillo Navarro}, and Bo~Friis Nielsen.
\newblock On the use of functional calculus for phase-type and related
  distributions.
\newblock DTU Compute Technical Report 2014-18, Technical University of
  Denmark, 2014.
\newblock URL
  \url{https://backend.orbit.dtu.dk/ws/portalfiles/portal/101854775/tr14_18_Nielsen_BF.pdf}.
\newblock Inspected version dated 30 October 2014.

\bibitem[Bouin et~al.(2020)Bouin, Dolbeault, Mischler, Mouhot, and
  Schmeiser]{Bouin2020}
E.~Bouin, J.~Dolbeault, S.~Mischler, C.~Mouhot, and C.~Schmeiser.
\newblock Hypocoercivity without confinement.
\newblock \emph{Pure and Applied Analysis}, 2\penalty0 (2):\penalty0 203--232,
  2020.
\newblock \doi{10.2140/paa.2020.2.203}.
\newblock URL \url{https://doi.org/10.2140/paa.2020.2.203}.

\bibitem[Bernard et~al.(2022)Bernard, Fathi, Levitt, and Stoltz]{Bernard2022}
E.~Bernard, M.~Fathi, A.~Levitt, and G.~Stoltz.
\newblock Hypocoercivity with {Schur} complements.
\newblock \emph{Annales Henri Lebesgue}, 5:\penalty0 523--557, 2022.
\newblock \doi{10.5802/ahl.129}.
\newblock URL \url{https://arxiv.org/abs/2003.00726v4}.

\bibitem[Fang et~al.(2025)Fang, Lu, and Tong]{Fang2024}
Di~Fang, Jianfeng Lu, and Yu~Tong.
\newblock Mixing time of open quantum systems via hypocoercivity.
\newblock \emph{Physical Review Letters}, 134:\penalty0 140405, 2025.
\newblock \doi{10.1103/PhysRevLett.134.140405}.
\newblock URL \url{https://arxiv.org/abs/2404.11503v2}.

\bibitem[Agresti and Hussein(2023)]{AgrestiHussein2023}
Antonio Agresti and Amru Hussein.
\newblock Maximal {$L^p$}-regularity and {$H^\infty$}-calculus for block
  operator matrices and applications.
\newblock \emph{Journal of Functional Analysis}, 285\penalty0 (11):\penalty0
  110146, 2023.
\newblock \doi{10.1016/j.jfa.2023.110146}.
\newblock URL \url{https://arxiv.org/abs/2108.01962v2}.

\bibitem[Vu and Saito(2022)]{VuSaito2022}
Tan~Van Vu and Keiji Saito.
\newblock Thermodynamics of precision in {Markovian} open quantum dynamics.
\newblock \emph{Physical Review Letters}, 128:\penalty0 140602, 2022.
\newblock \doi{10.1103/PhysRevLett.128.140602}.
\newblock URL \url{https://arxiv.org/abs/2111.04599v3}.

\bibitem[Bakewell-Smith et~al.(2025)Bakewell-Smith, Girotti, Gu{\c{t}}{\u{a}},
  and Garrahan]{BakewellSmith2025}
George Bakewell-Smith, Federico Girotti, M{\u{a}}d{\u{a}}lin Gu{\c{t}}{\u{a}},
  and Juan~P. Garrahan.
\newblock Bounds on fluctuations of first passage times for counting
  observables in classical and quantum {Markov} processes.
\newblock \emph{Journal of Statistical Physics}, 192:\penalty0 126, 2025.
\newblock \doi{10.1007/s10955-025-03506-w}.
\newblock URL
  \url{https://link.springer.com/article/10.1007/s10955-025-03506-w}.

\bibitem[Menczel et~al.(2026)Menczel, Flindt, Brange, Nori, and
  Gneiting]{Menczel2026}
Paul Menczel, Christian Flindt, Fredrik Brange, Franco Nori, and Clemens
  Gneiting.
\newblock Full counting statistics and first-passage times in quantum
  {Markovian} processes: Ensemble relations, metastability, and fluctuation
  theorems.
\newblock \emph{PRX Quantum}, 7:\penalty0 010304, 2026.
\newblock \doi{10.1103/4hc1-l8w4}.
\newblock URL
  \url{https://nori-physics.org/wp-content/uploads/PRXQuantum_7010304_8_Jan_2026.pdf}.

\bibitem[Silva et~al.(2023)Silva, Nurgalieva, and Wilming]{Silva2023}
Ralph Silva, Nuriya Nurgalieva, and Henrik Wilming.
\newblock Ticking clocks in quantum theory, 2023.
\newblock URL \url{https://arxiv.org/abs/2306.01829v1}.

\bibitem[Meier et~al.(2026)Meier, Minoguchi, Blasi, Haack, and
  Huber]{Correlated2026}
Florian Meier, Yuri Minoguchi, Gianmichele Blasi, G{\'e}raldine Haack, and
  Marcus Huber.
\newblock Exponential gain in clock precision using quantum correlated ticks,
  2026.
\newblock URL \url{https://arxiv.org/abs/2601.10785v1}.
\newblock Version 1; accepted in Physical Review X, 16 September 2026.

\bibitem[Grad et~al.(1988)Grad, Hernandez, and Mukamel]{Grad1988}
Jonathan Grad, Griselda Hernandez, and Shaul Mukamel.
\newblock Radiative decay and energy transfer in molecular aggregates: The role
  of intermolecular dephasing.
\newblock \emph{Physical Review A}, 37:\penalty0 3835--3846, 1988.
\newblock \doi{10.1103/PhysRevA.37.3835}.
\newblock URL \url{https://mukamel.ps.uci.edu/publications/pdfs/150.pdf}.

\bibitem[Prech et~al.(2025)Prech, Landi, Meier, Nurgalieva, Potts, Silva, and
  Mitchison]{Prech2025}
Kacper Prech, Gabriel~T. Landi, Florian Meier, Nuriya Nurgalieva, Patrick~P.
  Potts, Ralph Silva, and Mark~T. Mitchison.
\newblock Optimal time estimation and the clock uncertainty relation for
  stochastic processes.
\newblock \emph{Physical Review X}, 15:\penalty0 031068, 2025.
\newblock \doi{10.1103/rpls-mp8z}.
\newblock URL \url{https://arxiv.org/abs/2406.19450v2}.

\bibitem[Sinkovicz et~al.(2016)Sinkovicz, Kiss, and Asb{\'o}th]{Sinkovicz2016}
P.~Sinkovicz, T.~Kiss, and J.~K. Asb{\'o}th.
\newblock Generalized {Kac} lemma for recurrence time in iterated open quantum
  systems.
\newblock \emph{Physical Review A}, 93:\penalty0 050101(R), 2016.
\newblock \doi{10.1103/PhysRevA.93.050101}.
\newblock URL \url{https://real.mtak.hu/64849/1/PhysRevA.93.050101.pdf}.

\bibitem[Escola et~al.(2009)Escola, Eisele, Miller, and Paninski]{Escola2009}
Sean Escola, Michael Eisele, Kenneth Miller, and Liam Paninski.
\newblock Maximally reliable {Markov} chains under energy constraints.
\newblock \emph{Neural Computation}, 21\penalty0 (7):\penalty0 1863--1912,
  2009.
\newblock \doi{10.1162/neco.2009.08-08-843}.
\newblock URL
  \url{https://sites.stat.columbia.edu/liam/research/pubs/escola-markov-reliability.pdf}.

\bibitem[Fabiano(2000)]{Fabiano2000}
R.~H. Fabiano.
\newblock Coercive forms associated with elastic systems with damping.
\newblock \emph{Journal of Computational and Applied Mathematics}, 114\penalty0
  (1):\penalty0 159--171, 2000.
\newblock \doi{10.1016/S0377-0427(99)00294-0}.
\newblock URL
  \url{https://www.sciencedirect.com/science/article/pii/S0377042799002940}.

\end{thebibliography}

\par\smallskip\noindent\textit{Manuscript license.} \href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International (CC BY 4.0)}. Copyright \textcopyright\ 2026 Mark Gladden.
\end{document}